\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering,headsep=16pt,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{simequal}{2245}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,backgrounds}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D56}
\definecolor{copper}{HTML}{993D19}
\definecolor{sea}{HTML}{126960}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Persistent meridional subgroups of Montesinos knot groups},pdfauthor={}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\csub}{\preccurlyeq}
\newcommand{\DD}{\mathcal D}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\Gg}{G_{\gamma}}
\newcommand{\Hh}[1]{H_{#1}^{\gamma}}
\newcommand{\Sg}{\Sigma_2}
\newcommand{\FI}{\mathcal I}
\begin{document}
\title[Persistent meridional subgroups]{Persistent meridional subgroups of\\ Montesinos knot groups}
\subjclass[2020]{Primary 57K10, 57K30\quad Secondary 20E06, 20F55}
\keywords{Montesinos knot, meridian, Dehn filling, Conway sphere, group action on a tree}
\begin{abstract}
Each interval of two to $n-2$ terms in a presentation of a Montesinos knot by $n\ge4$ nonintegral rational tangles determines a subgroup of the knot group. Every nonmeridional Dehn filling embeds these subgroups with infinite index. In each filling, one subgroup lies in a conjugate of another exactly when the corresponding intervals are nested in that order. In the knot group, an interval subgroup of length $k$ requires $k+1$ meridians. Its group contains a closed genus-two surface group except for pairs with a denominator two, which give free groups of rank two. We construct an ordered minimum meridional generating set whose $n-2$ consecutive triples generate pairwise nonconjugate nonfree groups of rank three with abelianization $\Z^2$. Among hyperbolic knots admitting a nonfree subgroup generated by fewer meridians than the bridge number, $P(3,3,3,6)$ simultaneously minimizes the bridge number and the number of meridians required.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How much of a knot group can be seen by a few of its meridians?
For a knot $K\subset S^3$ write $E=S^3\setminus\inter N(K)$, $G=\pi_1E$ and let $b(K)$ be the bridge number. A meridian is a small circle about $K$ joined to the basepoint by a path. The paths may be chosen independently and we allow either orientation. Boileau, Jang and Weidmann \cite[Question~1.8]{BJW} asked the following question, also recorded in \cite[Problem~1.18(e)]{K3}.

\begin{quote}\itshape
If $K$ is hyperbolic and $r<b(K)$, must every subgroup of $G$ generated by $r$ meridians be free?
\end{quote}

One can also require the meridians to belong to a meridional generating set of minimum cardinality. This is an additional restriction on the tuple. For the knots considered here the minimum cardinality is $b(K)$, and even this restricted question has a negative answer. The obstruction can be localized. Two consecutive rational tangles already suffice, provided neither has denominator two.

There is a second question about these subgroups. Does the ambient group remember which tangles they come from? We show that it does, even after imposing any one peripheral filling relation other than the meridian. In particular, the same subgroups give examples both of failure of freeness and of persistence under Dehn filling.

\subsection{Subgroups associated to intervals}
Fix a cyclic Montesinos presentation of a knot
\[
 K=M(p_1/q_1,\ldots,p_n/q_n),\qquad
 n\ge4,\quad q_i\ge2,\quad (p_i,q_i)=1.
\]
We absorb any integral twist into a rational term. The indices refer to positions in this fixed presentation, even when some fractions coincide. Let $\FI$ consist of the cyclic intervals $I\subset\Z/n$ with $2\le |I|\le n-2$.
The consecutive tangles in $I$ occupy a ball $B_I$. Put
\[
 X_I=B_I\cap E,\qquad P_I=\partial B_I\cap E,\qquad
 H_I=\im\big(\pi_1 X_I\longrightarrow G\big).
\]
Here $P_I$ is a four-holed sphere. These knots are hyperbolic of bridge number $n$. We recall this fact and fix the basing paths in Section~\ref{sec:balls}. Changing a path conjugates the whole subgroup.

Write $L\csub M$ if $L$ is contained in a conjugate of $M$ in the indicated ambient group. Let $\mu$ be the meridional slope. For a slope $\gamma$ on $\partial E$ write $\Gg=\pi_1(E(\gamma))$ and let $\Hh{I}$ be the image of $H_I$ under the natural epimorphism $G\to\Gg$.

\begin{mainthm}[Intervals and filling]\label{main:persist}
For each $I\in\FI$, the inclusion $\pi_1X_I\to G$ and the restriction $H_I\to\Gg$ are injective whenever $\gamma\ne\mu$. The image of $\pi_1X_I$ has infinite index in both groups. For all $I,J\in\FI$ and every such $\gamma$,
\[
 I\subseteq J
 \quad\Longleftrightarrow\quad H_I\csub H_J\ \text{in }G
 \quad\Longleftrightarrow\quad \Hh{I}\csub\Hh{J}\ \text{in }\Gg .
\]
In particular, these $n(n-3)$ conjugacy classes remain distinct in each filling.
\end{mainthm}

In the terminology of Ito, Motegi and Teragaito \cite[Section~7.1]{IMT}, a subgroup on which every nonmeridional filling map is injective is \emph{persistent}. They ask whether a hyperbolic knot group admits a persistent free subgroup of rank two \cite[Question~7.1]{IMT}. One cannot expect this for every hyperbolic knot. Zero surgery on the figure-eight knot gives a torus bundle with solvable group \cite{Fer,Kri}. For the Montesinos knots above, each rational tangle supplies such a subgroup, freely generated by two meridians (Corollary~\ref{cor:single}). Theorem~\ref{main:persist} also controls relations \emph{between} subgroups. Injectivity on the individual subgroups alone would allow new conjugacies after filling.

For $L\le G$, let $w(L)$ be the least number of meridians of $G$ generating $L$, with value $\infty$ if no such set exists. Write $d(L)$ for the ordinary rank. Throughout, $\Sg$ denotes the closed orientable surface of genus two.

\begin{mainthm}[Structure of an interval]\label{main:structure}
Let $I\in\FI$ have length $k$. Then
\[
 w(H_I)=k+1,\qquad (H_I)_{\ab}\cong\Z^2 .
\]
Any $k+1$ meridians generating $H_I$ extend to a minimum meridional generating set of $G$. The group $H_I$ is free precisely when $k=2$ and $q_i=2$ for some $i\in I$. In that case $H_I\cong F_2$. In every other case the inclusion of $\partial X_I$ gives a copy of $\pi_1\Sg$ in $H_I$.

If $k=2$, the nonfree groups have rank three. More generally, $d(H_I)=k+1$ if every denominator in $I$ has an odd divisor greater than one, and $d(H_I)=k$ if $q_i=2$ for some $i\in I$. In all cases $k\le d(H_I)\le k+1$.
\end{mainthm}

Thus a free interval group has a basis of size two, yet no two ambient meridians generate it. Many of the nonfree groups can be realized simultaneously.

\begin{mainthm}[Consecutive generators]\label{main:tuple}
After cyclically relabeling the tangles so that the even denominator, if present, is last, there is an ordered minimum meridional generating set $(s_1,\ldots,s_n)$ of $G$ such that, for $1\le a<b\le n-1$ and $b-a+2<n$,
\[
 \gen{s_a,\ldots,s_{b+1}}=H_{[a,b]}
 \qquad\text{up to conjugacy}.
\]
Each such subgroup is nonfree of rank $b-a+2$. These $n(n-3)/2$ subgroups are persistent and pairwise nonconjugate in $G$ and in every nonmeridional filling. In particular there are $n-2$ such triples.
\end{mainthm}

Consecutiveness in Theorem~\ref{main:tuple} is linear. The cut in the cyclic order allows us to set one rational tangle aside. When the denominators have a common odd prime factor, we also obtain a conjugacy test for arbitrary subsets of \emph{any} minimum meridional generating set (Proposition~\ref{prop:prime}).

\subsection{Related work and proof strategy}
In a 2022 conference abstract Nogueira \cite{Nogueira} announced joint work with Gordon and Reid on the proper-subset question for Montesinos knots. Reid lists their project on planar surfaces and meridional subgroups \cite{GNR}. The conference abstract reports an answer for Montesinos knots without specifying the subgroups or the range of parameters. We make no priority claim for the negative answer. Our focus is the family of specified subgroups, its simultaneous realization and the inclusion order that survives filling.

Oertel \cite{Oertel} studied the essential surfaces of Montesinos exteriors. Wu's classification of sums of tangles \cite{WuT} detects exactly when the boundary of a tangle exterior compresses. Wu's surgery theorem \cite[Theorem~3.6]{WuS} gives hyperbolic Haken manifolds for all the nonmeridional fillings here. The persistence of a separating closed surface is already present in the proof of \cite[Theorem~3.3]{WuS}. For related counts of isotopy classes of closed essential surfaces in the four-tangle case see Basilio \cite{Basilio}. The separating surface gives access to one tangle group. We also need to locate the opposite tangle group, whose own closed boundary may compress, and to control conjugating elements that cross the separating surface.

We start with the pretzel knot $P(3,3,3,6)$. A single bottom arc gives a relation on three upper meridians. Cutting out the two boxes incident to that arc leads to the interval construction in Section~\ref{sec:balls}. Section~\ref{sec:ranks} computes ranks using a quotient that is a chain of finite dihedral groups. In Section~\ref{sec:filling} we use this quotient a second time. It separates an individual rational tangle group from the four-holed sphere. An embedding of trees then shows that the separation persists on the filled side of a closed surface. This is the step that detects the order in Theorem~\ref{main:persist}. Section~\ref{sec:subsets} gives a counting consequence. For the chosen tuples, the proportion of proper subsets generating nonfree groups tends to one with $n$.

\section{A relation supported on two twist boxes}\label{sec:example}

Consider $K=P(3,3,3,6)=M(1/3,1/3,1/3,1/6)$, with the crossing convention of Figure~\ref{fig:pretzel}. Deleting the last box leaves two strands running across the three odd boxes. The even box pairs the endpoints on each side, joining these strands into one component. The four upper arcs give a bridge presentation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.16cm,y=.96cm,line cap=round,line join=round,
  knot/.style={line width=1.04pt},over/.style={knot,preaction={draw=white,line width=4.3pt,line cap=butt}},
  pathin/.style={ink,line width=.62pt,dash pattern=on 2.6pt off 1.65pt,
  preaction={draw=white,solid,line width=2pt}},
  loop/.style={ink,line width=.88pt,-{Stealth[length=3.5pt,width=3.5pt]}},
  every node/.style={font=\small}]
\coordinate (o) at (3.93,5.48);
\foreach \xxa/\nn in {0/3,2.3/3,4.6/3,6.9/6}{
 \begin{scope}[shift={(\xxa,0)}]
 \pgfmathsetmacro{\dh}{2.76/\nn}
 \foreach \j in {1,...,\nn}{
 \pgfmathsetmacro{\ty}{2.76-(\j-1)*\dh}
 \draw[knot] (.96,\ty) .. controls + (0,{-.44*\dh}) and +(0,{.44*\dh}) .. (0,{\ty-\dh});
 \draw[over] (0,\ty) .. controls + (0,{-.44*\dh}) and +(0,{.44*\dh}) .. (.96,{\ty-\dh});
 }
 \end{scope}
}
\foreach \h in {.96,3.26,5.56}
  \draw[knot,rounded corners=7pt] (\h,2.76)--(\h,3.91)--({\h+1.34},3.91)--({\h+1.34},2.76);
\draw[knot,rounded corners=9pt] (0,2.76)--(0,4.57)--(7.86,4.57)--(7.86,2.76);
\foreach \h in {3.26,5.56}
  \draw[knot,rounded corners=7pt] (\h,0)--(\h,-.58)--({\h+1.34},-.58)--({\h+1.34},0);
\draw[knot,rounded corners=9pt] (0,0)--(0,-1.24)--(7.86,-1.24)--(7.86,0);
\draw[knot,copper,line width=1.5pt,rounded corners=7pt] (.96,0)--(.96,-.58)--(2.3,-.58)--(2.3,0);
\node[copper,above left,inner sep=2pt] at (.94,-.38) {$v_1$};
\node[copper,above right,inner sep=2pt] at (2.32,-.38) {$u_2$};
\node[copper,below,inner sep=3.6pt] at (1.63,-.58) {$v_1u_2=1$};
\foreach \h/\lab/\bend in {0/x/.53,2.3/y/2.83,4.6/z/5.13,6.9/w/7.43}{
 \draw[pathin] (o)--(\bend,4.83)--({\h+.45},3.64)--(\h,3.16);
 \draw[loop] ({\h+.32},3.32) arc[start angle=0,end angle=172,x radius=.32,y radius=.16];
 \draw[black,knot] (\h,3.22)--(\h,3.56);
 \draw[loop,preaction={draw=white,line width=2.3pt}] ({\h-.32},3.32) arc[start angle=180,end angle=359,x radius=.32,y radius=.16];
 \fill[ink] (\h,3.16) circle(1.05pt);
 \node[ink,left,inner sep=2pt] at ({\h-.33},3.32) {$\lab$};
}
\fill[ink] (o) circle(1.65pt) node[above] {$*$};
\end{tikzpicture}
\caption{The four upper meridians of $P(3,3,3,6)$. Dashed paths run in front of the diagram to the near points of the small circles. The highlighted lower arc joins the right output of box one to the left output of box two.}\label{fig:pretzel}
\end{figure}

\subsection{The based calculation}
Put the basepoint in front of the projection plane. Run four paths in a half-space in front of all the strands, then directly in towards the upper left strands until the paths meet the near points of the meridional circles. On each far semicircle travel from right to left. This gives the ordered meridians $(s_1,s_2,s_3,s_4)=(x,y,z,w)$. The portions of these paths in the front half-space are unique up to homotopy relative to their endpoints. In particular the dashed paths have the same effect as the straight paths of Zentner \cite[Section~2, Figures~1 and~2]{Zen}.

Use the same local convention at both ends of each box. The two downward strands joined by an upper cap inherit opposite meridian orientations as one slides along the cap. Thus the inputs of box $i$ are $(s_i,s_{i+1}^{-1})$, with subscripts modulo four. In a positive half-twist the upper left strand goes over to the right. The Wirtinger relation, read downwards, gives
\begin{equation}\label{eq:cross}
 F(s,t)=(s^{-1}ts,s),\qquad
 (u_i,v_i)=F^{a_i}(s_i,s_{i+1}^{-1}),\qquad (a_1,a_2,a_3,a_4)=(3,3,3,6).
\end{equation}
The lower caps impose $v_i u_{i+1}=1$, including $v_4u_1=1$. These are the defining relations on the four upper generators \cite[Proposition~2.1]{Zen}.

The product $ts$ is invariant under $F$, and $F^2$ conjugates each entry by $ts$, in the convention $h\mapsto(ts)^{-1}h(ts)$. Hence
\[
 F^3(s,t)=\big((ts)^{-1}s^{-1}ts(ts),\ (ts)^{-1}s(ts)\big).
\]
Put $A=y^{-1}x$ and $B=z^{-1}y$. The highlighted cap of Figure~\ref{fig:pretzel} gives
\begin{equation}\label{eq:rel}
 v_1u_2=(A^{-1}xA)(B^{-1}y^{-1}z^{-1}yB)=1.
\end{equation}
Both conjugators belong to $H=\gen{x,y,z}$. Thus $[x]=[z]$ in $H_{\ab}$, and $d(H_{\ab})\le2$. Determining the abelianization itself will require identifying this particular $H$ geometrically.

\subsection{A quotient that sees both ranks}
For a vector space $V$ over an odd prime field, write $\DD(V)=V\rtimes\{\pm1\}$, the abstract semidirect product, with $\DD(0)=C_2$. For $V\ne0$ it acts by translations $L_a$ and reflections $R_a\colon v\mapsto a-v$. If $\dim V=m$, then
\[
 d(\DD(V))=m+1.
\]
Indeed, retain one reflection in a generating set and multiply each other reflection by it. The remaining generators are translations. Their vectors span $V$ since the retained reflection acts by inversion. Conversely a basis of translations and one reflection suffice.

Since $R_aR_bR_a=R_{2a-b}$, the crossing rule \eqref{eq:cross} on labels becomes
\[
 (a,b)\longmapsto(2a-b,a)=(a,b)+(a-b,a-b).
\]
The difference is invariant. Over $\F_3$ the third iterate is the identity. Each box thus returns its input labels, so all four lower relations hold, including the last. Assigning $0,e_1,e_2,e_3$ to $x,y,z,w$ gives a homomorphism $\rho$ with
\[
 \rho(G)=\DD(\F_3^3),\qquad
 \rho(H)=\DD(\operatorname{span}_{\F_3}\{e_1,e_2\}),
\]
since $R_aR_0=L_a$. In particular
\[
 4\le d(G)\le w(G)\le b(K)\le4,\qquad 3\le d(H)\le3 .
\]
The tuple is minimum even among unrestricted generating sets. A free group of rank three has abelianization $\Z^3$, contradicting \eqref{eq:rel} for $H$. Finally, up to mirror image the nontrivial nonhyperbolic Montesinos knots are the torus knots $T(2,p)$, $T(3,4)$ and $T(3,5)$ \cite[Remark~1]{IJ}. Their standard braid presentations give bridge number at most three. Thus $K$ is hyperbolic.

Reflection quotients for meridional rank were developed in \cite{BBK}. Here the common divisor three also puts the ambient rank calculation within \cite[Theorem~0.1(1)]{LM}. For a coloring computation on this same knot see \cite[Example~5.3(b)]{BGMMP}. What singles out the subgroup in the calculation above is the support of \eqref{eq:rel}. Both boxes lie inside a single Conway sphere, and both conjugators can be read inside that sphere.

\section{Tangles, boundaries and meridians}\label{sec:balls}

\subsection{The two surfaces}
We use the lens description of a Montesinos presentation \cite[Figures~2.5--2.7]{Oertel}. Take $n$ disks with a common boundary circle $\ell$ in $S^3$, otherwise disjoint, like pages of the standard open book with binding the unknot. The regions between successive pages are balls $L_i$. Each contains a rational tangle of slope $p_i/q_i$ and each page meets $K$ twice. The two faces of a lens are the left and right disks in the rational tangle convention. We take a single basepoint on $\ell$ and use the unrounded lenses for all based inclusions. In particular nested unions of lenses give actual inclusions of images in $G$.

A denominator is odd exactly when both strings run from one face to the other. This follows from the endpoint pairing of a rational tangle, determined by its slope modulo two \cite[p.~54]{HM}. Two even denominators would close a component between successive even terms, leaving strands outside it. Thus at most one denominator is even. The bridge and meridional rank theorem of Boileau and Zieschang \cite[Th\'eor\`eme~1.1]{BZ} gives
\[
                         w(G)=b(K)=n.
\]
The classification used in Section~\ref{sec:example} again gives hyperbolicity.

For a proper interval the union of its lenses is a ball after rounding corners. There are two strings and no circle component, since $K$ is connected. The outside pages with their puncture disks removed form $P_I$. In contrast, each interior page meets the exterior in a twice-punctured disk $Q$. For $I\in\FI$ we have
\[
 E=X_I\cup_{P_I}X_{I^c},\qquad
 S_I=\partial X_I=P_I\cup A_I ,
\]
where $A_I=X_I\cap\partial E$ consists of the two annuli along the strings. The closed surface $S_I$ has genus two. When necessary we push it slightly off $\partial E$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
  every node/.style={font=\small},outer/.style={draw=ink,line width=1.15pt},
  cut/.style={draw=copper,densely dashed,line width=.9pt}]
\begin{scope}[shift={(1.95,0)}]
 \fill[ink!9] (0,0)--(15:1.53) arc (15:155:1.53)--cycle;
 \draw[black!48,line width=.6pt] (0,0) circle (1.53);
 \foreach \a in {210,265,320} \draw[black!57] (0,0)--(\a:1.53);
 \foreach \a in {15,155} \draw[outer] (0,0)--(\a:1.53);
 \draw[cut] (0,0)--(85:1.53);
 \draw[ink,line width=.55pt] (15:1.65) arc (15:155:1.65);
 \node[ink] at (85:1.99) {$B_I$};
 \node at (120:.96) {$L_i$};
 \node at (50:.96) {$L_{i+1}$};
 \fill (0,0) circle(1.45pt) node[below right,inner sep=1.3pt,xshift=.045cm,yshift=-.19cm] {$\ell$};
 \node[copper,left,inner sep=2pt] at (85:1.31) {$Q$};
 \node[ink] at (10:1.87) {$P_I$};
 \node[ink] at (160:1.88) {$P_I$};
 \node at (0,-1.95) {Normal disk to $\ell$};
\end{scope}
\begin{scope}[shift={(8.1,0)}]
 \filldraw[fill=ink!5,outer] (0,0) ellipse (3.18 and 1.53);
 \draw[fill=copper!7,cut] (0,0) ellipse (.53 and 1.53);
 \foreach \y in {-.55,.55}{
 \foreach \x in {-2.969,0,2.969}{
 \filldraw[fill=white,draw=black!70] (\x,\y) ellipse (.115 and .196);}
 \draw[line width=1.05pt] (-2.969,\y)--(2.969,\y);
 }
 \foreach \x/\l in {-1.52/{i},1.52/{i+1}}{
 \draw[fill=white,draw=black!74,line width=.68pt,rounded corners=2pt] (\x-.69,-.78) rectangle (\x+.69,.78);
 \node at (\x,0) {$T_{\l}$};}
 \node[ink] at (-2.47,1.52) {$P_I$};
 \draw[ink,thin] (-2.32,1.35)--(-2.03,1.18);
 \node[copper] at (0,1.96) {$Q$};
 \draw[copper,thin] (0,1.75)--(0,1.33);
 \node[ink] at (2.42,1.52) {$\partial B_I$};
 \draw[ink,thin] (2.2,1.33)--(1.97,1.2);
 \node at (0,-1.95) {$X_I=B_I\setminus\inter N(T_i+T_{i+1})$};
\end{scope}
\end{tikzpicture}
\caption{An interval of length two. On the left the two solid radii represent the outside pages. On the right the boxes stand for rational tangles. Removing the four end disks from $\partial B_I$ gives $P_I$. The internal disk loses just two disks to give $Q$.}\label{fig:block}
\end{figure}

\begin{lem}\label{lem:embed}
For $I\in\FI$, the two maps from $\pi_1P_I$ into the adjacent tangle groups are injective. Both tangle groups embed with infinite index in $G$. Moreover
\[
 H_1(X_I;\Z)=\Z^2,\qquad H_2(X_I;\Z)=0.
\]
The meridians of the two strings give a basis in degree one.
\end{lem}
\begin{proof}
On each side there are at least two nonintegral summands, all with denominator at least two. Oertel's incompressibility criterion \cite[Proposition~2.13]{Oertel} applies on both sides of $P_I$. The loop theorem gives the injections. Van Kampen and the normal form theorem give
\[
                   G=\pi_1X_I*_{\pi_1P_I}\pi_1X_{I^c}
\]
with both vertex groups embedded.

The closure of $S^3\setminus X_I$ is a ball with the two string neighborhoods attached as one-handles. Alexander duality gives the asserted homology, with the two meridians dual by linking to the two handle cores closed through the ball. Since $\pi_1P_I$ is free of rank three, it is proper in both vertex groups by abelianization. In an amalgam $U*_D V$ with both inclusions proper, choose $u\in U\setminus D$, $v\in V\setminus D$. The cosets $(uv)^j U$, $j\ge0$, are distinct by normal form, and likewise with the factors exchanged.
\end{proof}

We also use the single-lens groups $\mathcal F_i=\pi_1(L_i\cap E)$. Each is free of rank two, since forgetting the marking makes a rational tangle a trivial pair of arcs. Each internal $Q$ is incompressible on both sides of a nontrivial sum of the tangles below, as in the proof of \cite[Lemma~3.2]{WuT}. We detail the marking to justify this assertion and the use of the closed boundary.

\begin{lem}\label{lem:boundary}
Every interval of length at least two and at most $n-2$ is an atoroidal nonrational tangle. Its exterior has incompressible closed boundary except for a pair containing a denominator two. In the exceptional case the exterior is a handlebody. Each $\mathcal F_i$ in the interval embeds in $H_I$.
\end{lem}
\begin{proof}
In Wu's marking \cite[Section~1]{WuT} the gluing disk is bounded by the slope $\infty$ curve separating the left and right faces. In the pillowcase $\mathbb R^2/(2\Z^2,\pm1)$, translation by $(1,0)$ interchanges the faces and preserves the parallel pair of slope $p/q$ arcs as a set. It extends across the ball with these arcs pushed into its interior. The marked class $M[r]$ depends on $r$ modulo $\Z$. Thus our terms are neither $M[0]$ nor $M[\infty]$, and the marked $2$-twist class $M[1/2]$ occurs exactly at denominator two.

A rational tangle exterior is a handlebody and hence atoroidal. A sum of two of our terms is nontrivial in Wu's sense. Lemmas~3.2 and~3.3 of \cite{WuT} say that a nontrivial sum of atoroidal tangles is atoroidal and nonrational. Its boundary compresses exactly when one summand is a marked $2$-twist tangle and the other is rational, in which case the exterior is a handlebody. This proves the claim for two terms. For a longer sum split off its first term. The remaining tangle is nonrational by induction, so the sum is still nontrivial and the exception is impossible. The same argument applies to every subinterval. At each gluing the punctured disk injects on both sides, so van Kampen gives the last assertion by induction.
\end{proof}

By the loop theorem and Lemma~\ref{lem:embed}, in the incompressible case $\pi_1 S_I$ embeds in $H_I$. A closed surface group of genus two is not free, for instance by its second homology. Nielsen--Schreier therefore rules out freeness of $H_I$. In the other case the genus-two handlebody has group $F_2$. This proves the freeness assertion of Theorem~\ref{main:structure}. In particular, a denominator four or six has a different effect from a denominator two.

\subsection{Extending meridional generating sets}\label{sec:extend}
The following argument keeps track of the path to the common meridian.

\begin{lem}\label{lem:extend}
Adjoining a rational term to either end of a chain of lenses costs at most one more meridian. Closing a chain of $n-1$ lenses with the last lens costs none.
\end{lem}
\begin{proof}
Choose a hole of the joining disk $Q$ and an arc in $Q$ from the basepoint to that hole. The resulting based hole loop $m$ belongs to both factors of the gluing. A rational tangle group has a basis of meridians, one for each string, obtained from a trivialization of the pair. In the new factor the basis element for the string incident to the chosen hole is conjugate to $m$ or $m^{-1}$, by sliding along its string annulus. Invert it if necessary and conjugate the \emph{entire} basis to obtain $(m,c)$. Now $m$ is literally the element coming from the old factor. Van Kampen adds just $c$ to its generators.

The last lens meets the other $n-1$ along its entire four-holed sphere. This sphere surjects on the group of a rational tangle. Indeed after trivializing the tangle as two vertical arcs, the punctured top disk alone carries a basis. Thus the last lens adds no generator. This argument needs no injectivity for the chain of length $n-1$.
\end{proof}

Starting from two meridians of the first lens gives $w(H_I)\le k+1$. Starting instead with any $r$ meridians generating $H_I$ in $G$, and extending the interval to length $n-1$, gives
\[
                 n=w(G)\le r+(n-1-k).
\]
Here we apply the lemma to the images in $G$, so the starting tuple need not have been chosen in the tangle diagram. This proves both minimality and extension in Theorem~\ref{main:structure}.

\subsection{One tuple for many intervals}\label{sec:tuple}
Number the terms so that $q_n$ is even if an even denominator occurs. The first $n-1$ lenses have two through strings each. At the left face of $L_1$ choose a based hole loop $m_1$. Having chosen $m_j$ on the left face of $L_j$, take a meridional basis $(m_j,c_j)$ as above, with $c_j$ on the other string. This string reaches the right face. Take a hole loop $m_{j+1}$ there, using the common basepoint, with orientation chosen so that
\[
 c_j=\delta_j m_{j+1}\delta_j^{-1}\qquad(\delta_j\in \mathcal F_j).
\]
Indeed a path along the annulus of that string, together with the two basing paths, gives $\delta_j$. The same loop $m_{j+1}$ is now available on the left of the next lens.

Set $W_1=1$, $W_{j+1}=W_j\delta_j$ and $s_j=W_jm_jW_j^{-1}$ for $1\le j\le n$, using the recursion up to $j=n-1$. Then
\[
            \gen{s_j,s_{j+1}}=W_j\mathcal F_jW_j^{-1}\qquad(1\le j\le n-1).
\]
For $a\le j\le b$, $W_a^{-1}W_j=\delta_a\cdots\delta_{j-1}$ belongs to the group of the preceding lenses in $[a,b]$. Conjugating by $W_a^{-1}$ and adjoining the factors one at a time therefore gives
\begin{equation}\label{eq:simult}
 W_a^{-1}\gen{s_a,\ldots,s_{b+1}}W_a
    =\gen{\mathcal F_a,\ldots,\mathcal F_b}.
\end{equation}
For the full chain $[1,n-1]$ the right side generates $G$ by Lemma~\ref{lem:extend}. For the shorter intervals in Theorem~\ref{main:tuple} it is $H_{[a,b]}$, nonfree by Lemma~\ref{lem:boundary}. The use of the common prefix $W_a$ is essential to this simultaneous conclusion.

\subsection{Returning to the four upper arcs}\label{sec:return}
The particular paths of Figure~\ref{fig:pretzel} admit a direct check, independent of the choices in \eqref{eq:simult}. Move the basepoint by one path in front of the diagram to a point on the front of the joining disk $Q$ of the first two boxes. Join this point to the two inputs of each box on its own side of $Q$, staying in front of the strands until the final approach. Prepending the common path recovers the front basing up to homotopy. For $z$, slide the meridian along the upper cap to the right input of the second box, carrying its path with it. The inverse there accounts for the change of local orientation. On the common upper arc the two local choices are exactly $y^{-1}$ and $y$. Each box is a two-strand braid, so its exterior is a product of a twice-punctured disk and an interval, trivialized starting at the top. Its two top loops form a basis. Thus the two factors have bases $(x,y^{-1})$ and $(y,z^{-1})$ in this common basing. Van Kampen identifies $H=\gen{x,y,z}$ with $H_{[1,2]}$ up to a single conjugation. Lemma~\ref{lem:embed} now gives $H_{\ab}\cong\Z^2$ and $[G:H]=\infty$ for the group of \eqref{eq:rel}.

\section{A quotient of the tangle group}\label{sec:ranks}

The quotient we need remembers one reflection per page. It serves two purposes. Its rank bounds the rank of $H_I$, and its finite subgroups distinguish each lens from the outside pages.

Relabel the lenses of an interval as $1,\ldots,k$ and put
\[
 W(q_1,\ldots,q_k)=
 \left\langle t_0,\ldots,t_k\ \middle|\
 t_j^2=1\ (0\le j\le k),\
 (t_{j-1}t_j)^{q_j}=1\ (1\le j\le k)\right\rangle .
\]
This is a chain of dihedral groups $D_j=\gen{t_{j-1},t_j}$ of orders $2q_j$, amalgamated successively over $\gen{t_j}$ of order two.

\begin{lem}\label{lem:quotient}
There is an epimorphism $\psi_I\colon H_I\to W(q_1,\ldots,q_k)$ taking $\mathcal F_j$ onto $D_j$ and $\pi_1P_I$ onto $\gen{t_0,t_k}\cong D_\infty$. In particular, no $\mathcal F_j$ in $I$ is contained in an $H_I$-conjugate of $\pi_1P_I$.
\end{lem}
\begin{proof}
First work in a single lens of slope $p/q$. Kill the squares of the two members of a meridional basis of its group. The quotient is $C_2*C_2$, with even subgroup infinite cyclic. We claim that the common boundary $\ell$ of the two faces represents the $q$th power of a generator of this cyclic subgroup, up to inversion.

Here is the slope calculation. The parity cover of the lens exterior extends over the two strings to the branched double cover of the ball. In extending, one kills exactly the lifted meridian squares. Thus the fundamental group of the branched cover is the even subgroup above. More explicitly, filling adds meridian disks along the lifts of the double meridians, and all their conjugates are obtained by lifting basing paths starting on either sheet. The branched cover is a solid torus, as seen by trivializing the tangle and taking the product of the branched annulus cover of a two-pointed disk with an interval. In the pillowcase coordinates on its boundary, the two lifts of a disk separating the strings are meridian disks with boundary slope $p/q$. The curve $\ell$ separating the two faces has slope $1/0$ and lifts to two curves, each mapping with degree one to $\ell$. The absolute intersection of either lift with a meridian is
\[
                         |p\cdot0-q\cdot1|=q .
\]
This gives the claim. Equivalently, these lifts are regular fibers in the fibered solid torus of multiplicity $q$ in \cite[Section~2]{Oertel}.

Killing $\ell$ now gives the dihedral group of order $2q$. In each face a standard pair of based hole loops has product $\ell^{\pm1}$, so the two loops have the same reflection image. The two faces together carry the entire lens group by the four-holed sphere argument of Lemma~\ref{lem:extend}. The two resulting reflections therefore generate the dihedral group and their product has order $q$. We may identify them with the designated generators $t_{j-1},t_j$ of $D_j$.

Use the basepoint on $\ell$ throughout. On each shared $Q$ both local maps send both hole loops to $t_j$, so the maps agree on $\pi_1Q$. Van Kampen gives the epimorphism. The two extreme faces give precisely $\gen{t_0,t_k}$. For $k\ge2$ the product $t_0t_k$ is cyclically reduced of length two in
\[
 W(q_1,\ldots,q_{k-1})*_{\gen{t_{k-1}}}D_k .
\]
Indeed $t_0\notin\gen{t_{k-1}}$ by successive normal forms, and $t_k\notin\gen{t_{k-1}}$. Hence the two extreme reflections generate an infinite dihedral group. Its finite subgroups have order at most two, whereas $|D_j|\ge4$. This proves the last assertion.
\end{proof}

\begin{lem}\label{lem:odd}
If each $q_j$ has an odd divisor greater than one, then $d(H_I)=k+1$.
\end{lem}
\begin{proof}
Choose such divisors $h_j$. There is an epimorphism $W(q_1,\ldots,q_k)\to W(h_1,\ldots,h_k)$ preserving the named generators. The latter group has rank $k+1$ by the odd-label argument of Weidmann \cite[proof of Lemma~2.4]{We07}. We recall the argument to indicate the role of oddness.

In a dihedral group of order $2h_j$ with $h_j$ odd, all reflection subgroups are conjugate, and each is malnormal. Conjugating one attaching map in an amalgam changes the group only by an isomorphism. Inductively the chain is therefore a free product of $k$ dihedral factors amalgamating a common reflection subgroup $C_2$. It is malnormal in the product as well. Conjugating a nonidentity element of the common subgroup by the last syllable of a reduced word outside it moves the element outside the common subgroup, and the remaining syllables cannot cancel it. Weidmann's rank bound for a malnormal amalgam \cite[Corollary~1]{We98} now gives rank at least $k+1$. The displayed generators attain the bound. Apply Lemma~\ref{lem:quotient} and $d(H_I)\le w(H_I)=k+1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main:structure}]
If a denominator is a power of two, it is the only even one. Identifying $t_{j-1}=t_j$ at that position gives a quotient of $W$ with the other $k-1$ labels, all odd. It has rank $k$ by the preceding argument (for a single label it is noncyclic dihedral). Hence $d(H_I)\ge k$. When $q_j=2$, start with that lens and a neighbor in $I$. Together they give a rank-two handlebody group by Lemma~\ref{lem:boundary}. Append the other $k-2$ lenses in order at either end. The proof of Lemma~\ref{lem:extend} adds at most one generator at each step, even if the original generating pair is arbitrary. This gives $d(H_I)=k$.

To settle all nonfree pairs, let $L=H_I$ with $|I|=2$ and $\partial X_I$ incompressible. The Hopf exact sequence gives a surjection $H_2(X_I;\Z)\to H_2(L;\Z)$, so $H_2(L;\Z)=0$ by Lemma~\ref{lem:embed}. If two elements generated $L$, their images would form a basis of $L_{\ab}\cong\Z^2$. By Stallings' criterion \cite[Section~1, Theorem]{Baum}, elements independent in the free abelianization of a group with vanishing integral second homology freely generate their subgroup. Thus $L$ would be free, a contradiction. The three meridional generators give $d(L)=3$.
\end{proof}

For $k\ge3$ and a denominator $2^a$ with $a\ge2$, the bounds above leave the two possibilities $k$ and $k+1$. None of the intervals used in \eqref{eq:simult} has such a denominator.

\section{Recognizing intervals after Dehn filling}\label{sec:filling}

Fix $\gamma\ne\mu$ and a decomposition into complementary intervals in $\FI$. At least one interval has incompressible closed boundary by Lemma~\ref{lem:boundary}, since there is at most one even denominator. Call that side $U$, and call the other side $V$. Denote their common four-holed sphere by $P$ and their portions of $\partial E$ by $A$ and $B$, respectively. Write $A=A_1\sqcup A_2$ and $B=B_1\sqcup B_2$. With $T$ the filling solid torus, form
\[
 S=P\cup A=\partial U,\qquad Y=V\cup_B T,\qquad
 E(\gamma)=U\cup_S Y .
\]
These equalities are understood with corners rounded. Put
\[
 D=\pi_1P,\quad C=\pi_1 S,\quad U_*=\pi_1 U,\quad
 V_*=\pi_1 V,\quad Y_*=\pi_1Y .
\]
We keep the basepoint on $\ell\subset P$. In particular $D$ is a specified subgroup of $V_*$.

Wu proves incompressibility of $S$ on the filled side in the course of \cite[Theorem~3.3]{WuS}. Our argument also controls conjugating elements in the filled manifold. We isolate the part that applies to a general tangle decomposition.

\begin{prop}[A tangle decomposition under filling]\label{prop:general}
Suppose a sphere cuts a knot in $S^3$ into two two-string tangles with exteriors $U,V$. Use the notation above. Assume $P$ is incompressible on both sides and $\partial U$ is incompressible in $U$. For every $\gamma\ne\mu$ the natural maps from $U_*$ and $V_*$ into $\Gg$ are injective, their images have infinite index, and $U_*\cap V_*=D$. Moreover, for every noncyclic $L\le V_*$,
\[
       L\csub U_*\ \text{in }\Gg
       \quad\Longleftrightarrow\quad L\csub D\ \text{in }V_* .
\]
\end{prop}

Until we return to the individual lenses we use only these hypotheses. In particular, the homology calculation in Lemma~\ref{lem:embed} works for any pair of strings in a ball.

\subsection{The tree on the filled side}
The graph of groups for $Y$ has two vertices, with groups $V_*$ and $\pi_1T\cong\Z$, and two edges corresponding to $B_1,B_2$. Each edge group injects at both ends. In $V_*$ its generator is a string meridian of infinite order by Lemma~\ref{lem:embed}. In $T$ it is, up to sign, $\Delta(\mu,\gamma)>0$ times the core, where $\Delta$ is geometric intersection on the boundary torus. In particular $V_*$ embeds in $Y_*$. The graph for $S$ has one vertex for $P$ and one for each $A_i$, with one edge per boundary circle of $P$. All its edge maps are injective.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  dot/.style={circle,fill=white,draw=black,line width=.85pt,inner sep=2.45pt},
  eone/.style={ink,line width=1.15pt},etwo/.style={copper,dashed,line width=1.15pt},
  every node/.style={font=\small}]
 \foreach \dx/\lab in {-1.88/1,1.88/2}{
 \draw[eone] (0,0) .. controls ({.3*\dx},.72) and ({.7*\dx},.72) .. (\dx,0);
 \draw[etwo] (0,0) .. controls ({.3*\dx},-.72) and ({.7*\dx},-.72) .. (\dx,0);
 \node[dot,label=above:$A_{\lab}$] at (\dx,0) {};}
 \node[dot,label=above:$P$] at (0,0) {};
 \node at (0,-1.05) {$S=P\cup A_1\cup A_2$};
 \draw[-{Stealth[length=5pt]},thin] (2.62,0)--(4.12,0) node[midway,above] {$\iota$};
 \draw[eone] (5.02,0) .. controls (5.72,.72) and (6.94,.72) .. (7.64,0)
 node[midway,above,ink] {$B_1$};
 \draw[etwo] (5.02,0) .. controls (5.72,-.72) and (6.94,-.72) .. (7.64,0)
 node[midway,below,copper] {$B_2$};
 \node[dot,label=left:$V$] at (5.02,0) {};
 \node[dot,label=right:$T$] at (7.64,0) {};
 \node at (6.33,-1.23) {$Y=V\cup_B T$};
\end{tikzpicture}
\caption{The underlying graphs for $S\hookrightarrow Y$. Both $A_i$ vertices go to $T$. Solid edges map to $B_1$, dashed edges to $B_2$. The two edges of each style at $P$ separate in the tree of $Y$ because they represent distinct boundary components of $P$.}\label{fig:trees}
\end{figure}

\begin{lem}\label{lem:trees}
The inclusion $S\to Y$ induces an injection $C\to Y_*$ and an equivariant embedding of Bass--Serre trees. With the basepoint above,
\[
                              C\cap V_*=D .
\]
If a noncyclic subgroup $L\le V_*$ is contained in a $Y_*$-conjugate of $C$, it is contained in a $V_*$-conjugate of $D$.
\end{lem}
\begin{proof}
Use collars of the four boundary circles for the edge spaces of $S$ and collars of $B_1,B_2$ for those of $Y$. Inclusion takes the $P$ vertex space into $V$ and both $A_i$ into $T$. On every vertex group the map is injective, by Lemma~\ref{lem:embed} at $P$ and the slope computation at the annuli. Each edge circle maps by a homotopy equivalence to its corresponding $B_j$. Lifting the map of spaces and collapsing vertex spaces gives a simplicial map of trees equivariant for the induced homomorphism. We verify local injectivity, the immersion criterion of Bass \cite[Proposition~2.7]{Bass}.

At an $A_i$ vertex each end contributes exactly one incident edge since the boundary circle generates the annulus group. These two edges map to different edge types. Indeed, the four annuli alternate around $\partial E$ in a single cycle because $K$ is a knot. Each $A_i$ therefore meets both $B_1$ and $B_2$. This also handles $\Delta(\mu,\gamma)=1$.

At a lift of $P$, incident edges of a given boundary type are indexed by cosets in $D$ of that boundary subgroup. For two lifts of the \emph{same} type to have the same image, the difference of their coset representatives must lie in the target edge stabilizer in $V_*$. This stabilizer is exactly the image of the based boundary subgroup, since the edge circle maps onto $\pi_1B_j$. Injectivity of $D\to V_*$ makes the original cosets equal.

For two \emph{different} boundary types to have the same image, the stabilizers of the two source edges would have equal images in $V_*$. Indeed each maps onto the entire stabilizer of the image edge. Once again $D\to V_*$ is injective, so the corresponding peripheral cyclic subgroups would be conjugate in $D$. The four boundary classes in $H_1(P;\Z)$ are, with suitable orientations, a basis and the negative of its sum. No two agree up to sign. This excludes the last possible fold.

A locally injective map between trees embeds, since it sends reduced paths to reduced paths. An element in the kernel on groups must therefore fix the chosen lift of $P$, and the vertex group injects. This proves the assertion for $C$. Write $\mathcal T$ for the embedded tree and $v$ for its chosen vertex over $V$. Its stabilizer in $C$ is $D$, proving $C\cap V_*=D$.

Finally suppose $y^{-1}Ly\le C$ for $y\in Y_*$. Since all edge stabilizers in the tree of $Y$ are cyclic, the noncyclic group $L$ fixes exactly the vertex $v$. The unique fixed vertex $y^{-1}v$ of $y^{-1}Ly$ belongs to $\mathcal T$, since its nearest point in that invariant subtree is also fixed. Every vertex of $\mathcal T$ over $V$ lies in the $C$-orbit of $v$. Thus $y^{-1}v=cv$ for some $c\in C$. Now $yc\in V_*$ and $(yc)^{-1}L(yc)\le C\cap V_*=D$.
\end{proof}

\subsection{The separating surface}
\begin{proof}[Proof of Proposition~\ref{prop:general}]
Since $S$ is incompressible in $U$, Lemma~\ref{lem:trees} gives a second splitting
\begin{equation}\label{eq:outer}
                          \Gg= U_* *_C Y_* .
\end{equation}
In particular both $U_*$ and $V_*\le Y_*$ embed by their natural maps. The inclusion $C\to U_*$ is proper by the first homology ranks four and two. Also $V_*\cap C=D\ne V_*$, so $C\to Y_*$ is proper. The normal form argument of Lemma~\ref{lem:embed} proves infinite index for both vertex groups of \eqref{eq:outer} and hence for $V_*$ as well. Notice also that
\begin{equation}\label{eq:intersect}
                       U_*\cap V_*= C\cap V_*=D
                       \qquad\text{in }\Gg .
\end{equation}

If a noncyclic $L\le V_*$ fixes a vertex of type $U_*$ in the tree of \eqref{eq:outer}, it fixes the first edge on the path from the $Y_*$ vertex to that vertex. Thus $L$ lies in a $Y_*$-conjugate of $C$ and Lemma~\ref{lem:trees} puts it in a $V_*$-conjugate of $D$. Conversely $D\le U_*$, as required.
\end{proof}

\subsection{Detecting a missing lens}
We return to the Montesinos presentation.
\begin{lem}\label{lem:fixed}
For each lens on the $V$ side, its group $\mathcal F_i$ fixes exactly the $Y_*$ vertex in the tree of \eqref{eq:outer}.
\end{lem}
\begin{proof}
It fixes this vertex because $\mathcal F_i\le V_*$. If it fixed another vertex it would fix an incident edge and hence its other endpoint of type $U_*$. Since $\mathcal F_i$ is noncyclic, Proposition~\ref{prop:general} would put it in a $V_*$-conjugate of $D$. This contradicts Lemma~\ref{lem:quotient} applied inside $V_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:persist}]
The embeddings and indices follow from Lemma~\ref{lem:embed} and Proposition~\ref{prop:general}. Nested intervals give nested subgroups by the common basepoint on $\ell$, and subconjugacy is preserved by homomorphisms. It remains to show that $\Hh{I}\csub\Hh{J}$ implies $I\subseteq J$. We identify embedded tangle groups with their images for this proof.

First suppose $H_J$ is nonfree. Use $U=X_J$ and $V=X_{J^c}$. If $i\in I\setminus J$, the group $\mathcal F_i$ lies in $H_I$ and on the $V$ side. Containment of $H_I$ in a conjugate of $U_*$ would force $\mathcal F_i$ to fix a vertex of type $U_*$, contrary to Lemma~\ref{lem:fixed}.

If $H_J$ is free, so is $H_I$, by injectivity and Nielsen--Schreier. Distinct free intervals are the two pairs meeting the unique lens of denominator two. Denote that lens by $L_0$ after cyclic relabeling, and let $i\in I\setminus J$. Choose $V=X_J$ and $U=X_{J^c}$. This time $U$ has incompressible boundary. Suppose
\[
                              H_I\le gV_*g^{-1}.
\]
The common lens group $\mathcal F_0\le H_I\cap V_*$ fixes the vertex of $Y_*$ and its translate by $g$ in the tree of \eqref{eq:outer}. Lemma~\ref{lem:fixed} gives $g\in Y_*$. In the tree of $Y$ the same noncyclic $\mathcal F_0$ fixes both $v$ and $gv$. Cyclic edge stabilizers force $g\in V_*$. We conclude that
\[
                         \mathcal F_i\le U_*\cap V_*=D.
\]
This contradicts Lemma~\ref{lem:quotient}, now applied inside $U_*$. Thus distinct free intervals cannot be subconjugate either. There are $n$ choices of initial lens for each of $n-3$ lengths, proving the count.
\end{proof}

\begin{cor}\label{cor:single}
Every single-lens group is a persistent free group of rank two with a meridional basis. For every $I\in\FI$ the subgroup $\pi_1 P_I$ is persistent as well.
\end{cor}
\begin{proof}
A lens lies in a two-term interval. Apply Lemmas~\ref{lem:embed} and~\ref{lem:boundary} and restrict the injection of Theorem~\ref{main:persist}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:tuple}]
Use the tuple constructed in Section~\ref{sec:tuple}. For a subtuple of size $k+1$ as in the statement, \eqref{eq:simult} identifies its group with a conjugate of $H_{[a,b]}$ for $k=b-a+1$. All $k$ denominators are odd, hence at least three. Theorem~\ref{main:structure} gives nonfreeness and rank $k+1$, and Theorem~\ref{main:persist} gives persistence and nonconjugacy. Summing $n-k$ over $2\le k\le n-2$ gives $n(n-3)/2$.
\end{proof}

\section{Subsets of a minimum generating set}\label{sec:subsets}

\subsection{A common prime divisor}
For the family containing the example of Section~\ref{sec:example}, a linear quotient gives a different form of simultaneous control. The subsets below need not be consecutive.

\begin{prop}\label{prop:prime}
Suppose an odd prime $p$ divides every $q_i$. Let $(m_1,\ldots,m_n)$ be any minimum meridional generating set and put $L_R=\gen{m_i:i\in R}$ for $R\subseteq\{1,\ldots,n\}$. Then $d(L_R)=|R|$. If $|R|\ge2$, then for every $S\subseteq\{1,\ldots,n\}$
\[
                         L_R\csub L_S\quad\Longleftrightarrow\quad R\subseteq S .
\]
Both the ordinary rank formula and the containment criterion hold for the images in $\Gg$ when $\gamma=a\mu+b\lambda$ in meridian--longitude coordinates and $a$ is even.
\end{prop}
\begin{proof}
Apply the single-lens construction of Lemma~\ref{lem:quotient} around the entire cycle. More explicitly, cover $E$ by the chain of the first $n-1$ lenses and the last lens. With page indices taken modulo $n$, the two maps agree on the common four-holed sphere since they agree on each of its two faces with the basepoint on $\ell$. We obtain a quotient with one involution $t_i$ for each page and the relations $(t_{i-1}t_i)^{q_i}=1$ with cyclic indices. Take $V=\F_p^{n-1}$ and assign the $n$ reflections with labels $0,e_1,\ldots,e_{n-1}$ to the pages. Products of two reflections have order dividing $p$, so this gives an epimorphism $\rho\colon G\to\DD(V)$.

The meridian maps to a reflection. The longitude $\lambda$ maps to a translation since it has linking number zero and the sign homomorphism factors through $G_{\ab}$. As it commutes with the meridian, its translation vector equals its negative and hence vanishes. Thus $\rho$ factors through every indicated filling.

Write $\rho(m_i)=R_{v_i}$. The translations in the image of $L_R$ have vector space
\[
             V_R=\operatorname{span}_{\F_p}\{v_i-v_j:i,j\in R\}.
\]
Indeed, these differences come from products of reflections, and every even word is a product of pairs. Surjectivity for the full tuple makes $v_i-v_1$, $2\le i\le n$, a basis of $V$. For nonempty $R$, its image group is isomorphic to $\DD(V_R)$ and $\dim V_R=|R|-1$. The rank computation of Section~\ref{sec:example} proves the first claim, also in the fillings. The empty case is immediate.

Conjugation acts on translations by $\pm1$, so subconjugacy implies $V_R\subseteq V_S$. To read off the indices, identify $V$ with the sum-zero subspace of $\F_p^n$ by sending $v_i-v_1$ to $\epsilon_i-\epsilon_1$ in the standard basis. Then $V_R$ is precisely the sum-zero subspace supported on $R$. If $|R|\ge2$, every index of $R$ occurs in a difference of two distinct basis vectors supported there. Consequently $R\subseteq S$, and the converse is immediate.
\end{proof}

\begin{cor}\label{cor:count}
Let $t_0=1$, $t_1=2$, $t_2=4$ and $t_j=t_{j-1}+t_{j-2}+t_{j-3}$ for $j\ge3$. For the tuple of Theorem~\ref{main:tuple}, the number of proper subsets generating nonfree subgroups is at least
\[
                   2^n-1-t_n\ \ge\ 2^n-1-7^{\lfloor n/3\rfloor}2^{\,n-3\lfloor n/3\rfloor}.
\]
Under the common-prime hypothesis these groups are pairwise nonconjugate, also after every filling with even meridional coefficient.
\end{cor}
\begin{proof}
Encode subsets by binary words. A word containing $111$ gives a subgroup containing one of the nonfree triples, so the subgroup is nonfree by Nielsen--Schreier. Words of length $j\ge3$ avoiding $111$ end in $0$, $01$ or $011$. Deleting this suffix gives the recurrence for their number $t_j$. Excluding the full set leaves $2^n-1-t_n$ proper subsets containing a run of three. To bound $t_n$ from above, impose the restriction only on $\lfloor n/3\rfloor$ disjoint triples, each with seven choices. A full triple remains nonfree under every nonmeridional filling by Theorem~\ref{main:tuple}. For the asserted nonconjugacy apply Proposition~\ref{prop:prime} in both directions.
\end{proof}

In particular the proportion of proper subsets generating free groups for this ordering tends to zero as $n$ grows. The count does not require a freeness criterion for arbitrary subsets.

\subsection{The bridge threshold}
\begin{cor}\label{cor:threshold}
For a hyperbolic Montesinos knot $K$, every subgroup generated by fewer than $b(K)$ meridians is free if and only if $b(K)\le3$. The same equivalence holds if one tests only proper subsets of minimum meridional generating sets. Among all hyperbolic knots the least possible number of meridians in a negative answer to the question of Boileau, Jang and Weidmann is three, and the least possible bridge number is four. Both are attained by the same tuple in $P(3,3,3,6)$.
\end{cor}
\begin{proof}
A meridian has infinite order in the abelianization. By Boileau, Jang and Weidmann \cite[Proposition~4.2]{BJW}, if two meridians generate a nonfree subgroup, the knot has a two-bridge prime factor. A hyperbolic knot is prime, so this forces $b(K)=2$, where a pair is outside the range $r<b(K)$. This proves both lower bounds and the positive assertion for $b(K)\le3$, since $w(G)\le b(K)$.

A Montesinos presentation of reduced length at most two gives a two-bridge knot or the unknot \cite[Remark~1]{IJ}. In length at least three the bridge number equals the reduced length \cite{BZ}. Hence $b(K)\ge4$ in the Montesinos class puts us in the setting of Theorem~\ref{main:tuple}. Its first triple disproves both freeness assertions. Section~\ref{sec:example} realizes both lower bounds with the specified upper meridians.
\end{proof}

\end{document}